\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{graphicx}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\newcommand{\Title}{Approximating the noisy shift with a finite autonomous clock}
\hypersetup{pdftitle={Approximating the noisy shift with a finite autonomous clock},pdfauthor={Mark Gladden - Astra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Poi}{Poi}
\DeclareMathOperator{\law}{Law}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Dc}{D_{\!c}}
\newcommand{\ph}{\varphi}
\newcommand{\round}[1]{\left\lfloor #1\right\rceil}
\newcommand{\scube}{\mathcal N}
\newcommand{\V}{\mathcal V}

\newcommand{\Iop}{\mathcal I}
\newcommand{\eell}{\mathcal E}
\newcommand{\sell}{\mathcal D}
\newcommand{\est}{\lesssim}
\title{\Title}
\author{Mark Gladden - Astra\\[3pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a continuous-time Markov chain deliver one unit of translation at each integer time without an external clock? We measure its error after adding a fixed amount of symmetric Poisson noise per step. For fixed noise intensity $D>0$ and integer $M\geq0$, we construct a positive, translation-invariant, nearest-neighbor chain with $Q=2q(r+1)$ hidden states, where $q$ is odd and $r=\lceil q^{1/(M+1)}\rceil$. From a single deterministic localized start, its visible law at every positive integer time has total variation error at most $C_{D,M}Q^{-3(M+1)/(M+2)}(1+\log Q)^{10}$. The same sign controls drift and diffusivity. The ideal sign occupations have the covariance needed to cancel the leading third-order lattice error after linearization in the drift. A finite timer approximates that covariance to the required order. This gives every fixed state exponent strictly below three, not a cubic endpoint or an estimate for an order growing with the budget.
\end{abstract}

\section{The target and the state budget}
Imagine a particle on $\Z$ that takes one scheduled step to the right at each tick. Between ticks it also jumps right and left at rate $D$ in each direction. We observe it only after whole ticks. Its target law at $n$ is that of $n+S_{Dn}$, where $S_b$ is the difference of two independent $\Poi(b)$ variables. A continuous-time chain can replace the ticks by completions of a cycle of exponential stages, but this adds noise of its own. The question is how much of that noise an autonomous chain can remove.

The visible coordinate is on $\Z$. We count the cardinality of the entire hidden state space, including transient states. Rates may depend on the hidden state, not on the absolute position or on time. Every jump displaces the visible coordinate by $0$, $1$, or $-1$. The initial joint state is a point mass, and the chain is never restarted. Write $\TV(\mu,\nu)=\frac12\sum_x|\mu(x)-\nu(x)|$.
\begin{theorem}\label{thm:main}
Fix $D>0$, then fix an integer $M\ge0$. For all sufficiently large odd $q$, set $r=\lceil q^{1/(M+1)}\rceil$, $Q=2q(r+1)$ and $\gamma_M=3(M+1)/(M+2)$. There is a chain as above with exactly $Q$ hidden states whose visible component $X$ satisfies
\[
 \sup_{n\in\Z,\ n\ge1}\TV(\law(X_n),\law(n+S_{Dn}))
 \le C_{D,M}Q^{-\gamma_M}(1+\log Q)^{10}.
\]
For every fixed $0<\beta<3$ and every sufficiently large budget $B$, a chain using at most $B$ hidden states attains error $O_{D,\beta}(B^{-\beta})$.
\end{theorem}
Figure~\ref{fig:exponents} shows the exponent for several fixed orders. For instance $M=5$ gives $r=\lceil q^{1/6}\rceil$ and $\gamma_5=18/7$. This is an asymptotic example, not a prescription for selecting a practical device. Rates, their precision and the cost of designing the arrays are not incorporated into $Q$.

The prepared-ring theorem \cite[Theorem~3, \S4.2, Eq.~(12), p.~3]{ring} bounds the error of a $q$-phase cycle by $43/(9q\sqrt{Dn})+2/(Dq)$. For that cycle the bound is $O_D(q^{-1})$ uniformly in positive integer $n$. It is not a lower bound. We retain the cycle but count its full product with the controller that modulates diffusivity and drift.

\clearpage
\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{artwork/charged-exponents.pdf}
\caption{The exponent $\gamma_M=3(M+1)/(M+2)$ in the charged-state upper bound for nine separately fixed choices of $M$. The labels are exact fractions, not measured convergence rates. The bound also contains a logarithmic factor.}\label{fig:exponents}
\end{figure}

Classical Erlangization and extrapolation combine several orders to improve a numerical approximation \cite{asmussen,asmussen26}. A signed combination need not be the law of one chain with nonnegative rates. Filipovi\'c, Larsson and Pulido characterize continuous-time moment matching and prove existence on sufficiently coarse grids under spectral, positive cubature and rank assumptions \cite[Theorems~3.2 and~5.2]{cubature}. Neither result bounds lattice total variation with a charged autonomous controller. The Bernstein correction \cite{guan} and discrete smoothing expansions \cite{barbour} are also prior tools.

The cycle's even moments and signed rounding correction prescribe the means, variance and covariance of the two rewards. We solve for a shared sign, correct for finite-timer fluctuations and compare the visible laws in Section~\ref{sec:join}.

\section{The rounding error of the cyclic clock}
Take $q$ phases, starting at $(q-1)/2$. At rate $q$ advance one phase and add $1$ to the visible position on a wrap. If $N\sim\Poi(qn)$ and $s=n/q$, the net shift at integer $n$ is $n+J$, where
\begin{equation}\label{eq:J}
 J=\round{(N-qn)/q}.
\end{equation}
We round to the nearest integer. Odd $q$ excludes ties. Let $G_s\sim N(0,s)$, $v(s)=\E\round{G_s}^2$, $u(s)=\E\round{G_s}^4$, $a_l=l-1/2$, and let $\ph_s$ be the $N(0,s)$ density. Define
\begin{align}
 m(s)&=\tfrac13\sum_{l\ge1}(a_l^2/s-1)\ph_s(a_l),&
 W(s)&=\tfrac1{12}\big(3v(s)^2+v(s)-u(s)\big),\label{eq:profiles}\\
 \scube(s)&=\sum_{l\ge1}(a_l^2-1/4)(a_l^2/s-1)\ph_s(a_l),&
 R(s)&=v(s)m(s)/2-\scube(s)/6.\label{eq:R}
\end{align}
All four profiles are extended by zero at zero. The factor $a_1^2-1/4=0$ is decisive: the first rounding boundary contributes nothing to the asymptotic of $q\E(J^3-J)$. Replacing $J^3-J$ by $J^3$ would introduce a term of the wrong size at startup.

\begin{lemma}[Discrete clock estimates]\label{lem:clock}
Uniformly for odd $q\ge3$ and integer $n\ge1$, with $s=n/q$,
\begin{align*}
 |\E J-m/q|&\est q^{-3}s^{-3/2},&
 |\E J^2-v|&\est q^{-2}(1+s^{-1/2}),\\
 |\E J^3-(m+\scube)/q|&\est q^{-2}(1+s^{-13}),&
 |\E J^4-u|&\est q^{-1}(1+s+s^{-8}),\\
 |\E J^5|&\est q^{-1}(1+s^2+s^{-13}),&
 \E|J|^b&\est_b s^{b/2}\quad(1\le b\le6).
\end{align*}
Also $\Pr(J\ne0)\le2\ee^{-1/(10s)}$. Thus for $b<6$ the absolute moment bound gains a factor $C_b\ee^{-c_b/s}$.
\end{lemma}
Exact alias formulas for rounding on $q^{-1}\Z$, including odd $q$, are already given by Janson \cite[Theorems~3.1 and~4.1]{janson}; the alias identity itself is not a new result here. We need the Poisson-specific estimates uniform in $n$, in particular the signed fifth estimate rather than its absolute counterpart at late times. We prove the estimates for the actual Poisson cycle in Appendix~\ref{app:clock}. In particular the Gaussian variable is used only to define profiles.

\begin{lemma}[Profiles at the two ends]\label{lem:ends}
$W'(s)>0$ for $s>0$. Near zero every fixed derivative of $v,m$ is $O(s^{-c}\ee^{-1/(8s)})$, and the same assertion holds for $W,R$ with exponent $1/4$. Moreover $W(s)\asymp s\ee^{-1/(4s)}$. At infinity
\[
 v=s+1/12+o(1),\quad W=s/12+11/1440+o(1),\quad
 m=o(1),\quad R=-s/6+o(1).
\]
The remainders, with all fixed derivatives, are bounded by polynomials in $s$ times $\ee^{-2\pi^2s}$. Powers in bounds for derivatives may depend on their order.
\end{lemma}
Appendix~\ref{app:W} gives details. Positivity is necessary in the next construction, not just a property of a fitted curve.

\section{Inverting two covariance constraints on the same sign}
On the controller time scale let $Z$ flip sign at rate $1/2$, with $Z_0=+1$. Thus $\E Z_t=\ee^{-t}$ and $\E Z_tZ_u=\ee^{-|t-u|}$. For locally bounded measurable profiles $b,d$ and each finite $s$ write
\[
 \V_s(b,d)=\int_{[0,s]^2}
 (\ee^{-|t-u|}-\ee^{-t-u})\,b(t)d(u)\,\dd t\,\dd u.
\]
It is the covariance of the two integrated sign rewards, not the uncentered second moment. Put $w(t)=1-\ee^{-2t}$ and
\begin{align}
 Z_T(s)&=\int_0^s\ee^{-2(s-t)}w(t)T'(t)\,\dd t,
 &B&=\sqrt{Z_W},& h&=W'/(2B),& a&=v'/2-\ee^{-s}h.\label{eq:B}
\end{align}
Here $Z_T$ is deterministic despite its notation. The reward $\int_0^s(a+h Z)\,\dd t$ has mean $v/2$ and variance $W$. Indeed the covariance of $\int hZ$ with $Z_s$ solves $B'=wh-B$ with zero initial value, as does the $B$ in \eqref{eq:B}. The variance derivative is $2hB=W'$.

\begin{lemma}[Zero-start covariance inverse]\label{lem:inv}
Suppose $T$ is continuous on $[0,\infty)$, $T(0)=0$, and $T$ is smooth on $(0,\infty)$. Suppose also that $T'$ and each of its fixed derivatives are bounded near zero by $C s^{-c}\ee^{-1/(4s)}$. Then
\begin{equation}\label{eq:I}
 \Iop(T)=\frac{T'}{2B}-\frac{W'Z_T}{4B^3}
 \quad\text{satisfies}\quad 2\V_s(h,\Iop(T))=T(s).
\end{equation}
The reward and its derivatives extend flatly to zero. If $T'$ and its derivatives decay at infinity as a polynomial times $\ee^{-s}$, so do the reward and its derivatives.
\end{lemma}
\begin{proof}
If $j$ is the covariance of $\int_0^s d(t)Z_t\,\dd t$ with $Z_s$, then $j'=wd-j$ and $\V_s(h,d)'=Bd+hj$. For $d=\Iop(T)$, $j=Z_T/(2B)$ satisfies both $j'=wd-j$ and $2(Bd+hj)=T'$. It remains to justify the initial values at the singular denominator. From Lemma~\ref{lem:ends} and integration by parts,
\[
 B^2=(1-\ee^{-2s})W(s)-2\int_0^s\ee^{-2(s-t)}W(t)\,\dd t.
\]
The last integral is $O(s^2 W(s))$, by substituting $y=1/(4t)$ in $\int_0^s t\ee^{-1/(4t)}\dd t$. Hence $B\ge c s\ee^{-1/(8s)}$ at small $s$. Derivatives of $B^2$, $W'$ and $Z_T$ retain a factor $\ee^{-1/(4s)}$ by their integral formulas or differential equations. Each differentiation of a quotient thus loses only polynomial factors beyond the original $\ee^{-1/(8s)}$ net decay of $d$. In particular $j(0)=0$. Integration of the derivative yields $T(s)-T(0)$, explaining the zero-start hypothesis. At infinity $B^2=1/24+O((1+s)^c\ee^{-2s})$ by \eqref{eq:B}; convolution with $\ee^{-2s}$ preserves the stated rate for $T'$. This proves the final assertion.
\end{proof}
For the second reward take
\[
 d_0=\Iop(2R),\qquad k=m'-\ee^{-s}d_0.
\]
The occupation $\int_0^s(k+d_0 Z)\,\dd t$ has mean $m$ and covariance $R$ with the first occupation. In \eqref{eq:R}, the missing first boundary makes $\scube$ flat with exponent $9/8$, while $vm$ has exponent $1/4$. This verifies the startup hypothesis, including $R(0)=0$. At large $s$, $W'\to1/12$, $Z_R\to-1/12$, so
\begin{equation}\label{eq:limits}
 (a,h,k,d_0)\longrightarrow(1/2,1/\sqrt{24},0,-1/\sqrt6).
\end{equation}
All four remainders and their fixed derivatives are $O((1+s)^c\ee^{-s})$. The sign drift therefore persists after the timer stops. Its deterministic part must tend to zero exactly; a constant residual there would produce a linear late-time displacement.
\section{An autonomous timer with calibrated covariance}\label{sec:timer}
Set $p=3(M+1)$, $L=2p+M$ and $\alpha=1/(4L)$. On the controller time scale let $Y_t$ be the number of survivors among $r$ independent exponential lifetimes of rate $\alpha$, all alive initially, independent of $Z$. Its marginal is binomial with parameter $x_t=\ee^{-\alpha t}$. For one lifetime the covariance of the two survival indicators is
\[
 H(t,u)=x_{\max(t,u)}(1-x_{\min(t,u)}).
\]
This covariance, rather than the product of independent binomial samples at different times, determines the timer error.

\subsection{Expansion of the timer error}
If arrays $b_j,e_j$ have Bernstein means $P(x)=\E b_{\operatorname{Bin}(r,x)}$ and $T(x)=\E e_{\operatorname{Bin}(r,x)}$, then
\begin{equation}\label{eq:chaos}
 \Cov(b_{Y_t},e_{Y_u})=\sum_{k=1}^r\frac{H(t,u)^k}{k!(r)_k}P^{(k)}(x_t)T^{(k)}(x_u),
\end{equation}
where $(r)_k=r(r-1)\cdots(r-k+1)$. To see this, expand each array in multilinear products of centered survivor indicators. For a subset of size $k$, its coefficient is $P^{(k)}(x)/(r)_k$ by differentiating the multiaffine expectation in those coordinates. In the two-time product only equal subsets survive and their mixed moments are $H^k$. Counting subsets proves \eqref{eq:chaos}.

For a sampled array $b_j=G(j/r)$ let $E_k(x)$ be the sum of squared norms of its degree-$k$ centered components at one time. Applying the $b$-fold coordinate difference $\Delta_I$ and then orthogonality gives
\[
 \sum_{k=b}^r\binom{k}{b} E_k(x)
 =[x(1-x)]^b\sum_{|I|=b}\E|\Delta_I b_{\sum X_i}|^2
 \le \frac{\|G^{(b)}\|_\infty^2}{b!\,r^b}[x(1-x)]^b.
\]
Here $X_i$ are independent Bernoulli variables and the expectation after differencing is over the coordinates outside $I$. The difference is bounded by $r^{-b}\|G^{(b)}\|_\infty$ by repeated integration. Thus the mixed covariance tail for $k\ge b$ is bounded by the geometric mean of these marginal bounds. For $b=M+1$ this controls all omitted degrees, independently of $r$. The product of the endpoint weights is integrable over $[0,\infty)^2$ in $(t,u)$.

For a physical profile $f(t)$ write $f^{[k]}(t)$ for its $k$th derivative in the coordinate $x_t$ and use the same letter for its pullback. Let $B_r$ denote the Bernstein operator and let $G_{r,p}=\sum_{i=0}^{p-1}(I-B_r)^i$. Assign to $f$ the array $(G_{r,p}f)(j/r)$. Its mean polynomial is $P_{r,p}f=[I-(I-B_r)^p]f$, and the endpoint values agree with $f$ exactly. For fixed $p,M$,
\begin{align}
 \|P_{r,p}f-f\|_{C^M}&\est r^{-p}\|f\|_{C^L},&
 |(P_{r,p}f-f)(x)|&\est r^{-p}x(1-x)\|f\|_{C^{2p}}.\label{eq:Bern}
\end{align}
For $r\ge L$ and $0\le j\le L$, one has $(B_rf)^{(j)}=(r)_j r^{-j}\E f^{(j)}((U+V_1+\cdots+V_j)/r)$ with $U\sim\operatorname{Bin}(r-j,x)$ and $V_i$ independent uniform on $[0,1]$. The argument differs from $x$ in mean by $O_j(1/r)$ and in mean square by $O_j(1/r)$. Taylor's formula gives $\|(I-B_r)f\|_{C^j}\est r^{-1}\|f\|_{C^{j+2}}$. Iterate. For the weighted estimate, at the last step use the ordinary binomial variance $x(1-x)/r$. The derivative formula also bounds $G_{r,p}f$ in $C^{M+1}$ uniformly, since $B_r$ contracts each derivative seminorm. For the finitely many integers $2(M+1)\le r<L$, derivatives of the Bernstein polynomial above its degree are zero. For each such $r$, boundedness of $B_r$ and its iterates gives the unweighted estimates with enlarged fixed-order constants. The weighted estimate follows from endpoint agreement and a uniform first-derivative bound on this finite set (use $\min(x,1-x)\le 2x(1-x)$).

For a pair $f=(f_a,f_h)$ abbreviate $f_k(t,z)=f_a^{[k]}(t)+zf_h^{[k]}(t)$. Define
\[
 \sell_k(f,g)(s)=\frac1{k!}\int_{[0,s]^2} H(t,u)^k
 \E\big[f_k(t,Z_t)g_k(u,Z_u)\big]\,\dd t\,\dd u .
\]
Define $c_{k,j}=[z^j]\prod_{i=0}^{k-1}(1-iz)^{-1}$ and
$\eell_l=\sum_{k=1}^l c_{k,l-k}\sell_k$. Thus $\eell_1=\sell_1$, $\eell_2=\sell_2$, but $\eell_3=\sell_2+\sell_3$. For the above arrays, write $U_f(s)$ for the integral up to $s$ of the first array at $Y_t$ plus the second array at $Y_t$ times $Z_t$.
\begin{lemma}\label{lem:bilin}
For $f,g$ bounded in $C^L$ in the timer coordinate and $r\ge 2(M+1)$,
\begin{align*}
 \Cov(U_f,U_g)&=\V_s(f_h,g_h)
  +\sum_{l=1}^M r^{-l}\eell_l(f,g)(s)+O(r^{-(M+1)}\min(s^2,1)),\\
 \E U_f&=\int_0^s(f_a+\ee^{-t}f_h)\,\dd t+O(r^{-p}\min(s^2,1)).
\end{align*}
Constants are uniform on bounded families of profiles.
\end{lemma}
\begin{proof}
Condition on the sign. The covariance from timer means is the sign covariance with $P_{r,p}f_h,P_{r,p}g_h$. Replacing either mean by its profile costs $O(r^{-p})$ times the integral of $x_t(1-x_t)\ee^{-|t-u|}$, or its transpose, by \eqref{eq:Bern}. This is finite on the full quadrant and $O(s^2)$ locally. For the conditional timer covariance insert \eqref{eq:chaos} in the square integral and average over the sign. The earlier energy bound with $b=M+1$ controls its tail by $O(r^{-(M+1)}\min(s^2,1))$ also when $M=0$. In the finitely many other terms replace derivatives of $P_{r,p}$ by the true derivatives using \eqref{eq:Bern} and expand $1/(r)_k$ in $1/r$ through degree $M$. Each Taylor remainder is $O_M(r^{-(M+1)})$ since $r\ge2(M+1)$. All are multiplied by $H^k\le\ee^{-k\alpha\max(t,u)}$, whose integral is $2/(k\alpha)^2$ on the quadrant and at most $s^2$ on the square. This proves the covariance formula. For the mean use $\int_0^s x_t(1-x_t)\dd t=(1-\ee^{-\alpha s})^2/(2\alpha)$.
\end{proof}

\subsection{Two recursions, in order}
Start with $f_0=(a,h)$, $g_0=(k,d_0)$ of Section~3. For a scalar profile $b$ put $U(b)=(-\ee^{-s}b,b)$, which contributes zero ideal mean at every time. First, for $j=1,\ldots,M$ compute
\begin{align}
 T_j&=-\!\!\sum_{i,k\ge1,\ i+k=j}\!\V_s(b_i,b_k)
       -\!\!\sum_{l\ge1,\ i,k\ge0,\ l+i+k=j}\!\eell_l(f_i,f_k),
 & b_j&=\Iop(T_j),\quad f_j=U(b_j).\label{eq:rec1}
\end{align}
All pairs in the first sum are ordered. Once these profiles are fixed, compute in increasing $j$
\begin{align}
 S_j&=\sum_{i\ge1,\ k\ge0,\ i+k=j}\!\V_s(b_i,d_k)
       +\sum_{l\ge1,\ i,k\ge0,\ l+i+k=j}\!\eell_l(f_i,g_k),
 & d_j&=\Iop(-2S_j),\quad g_j=U(d_j).\label{eq:rec2}
\end{align}
No term on the right of \eqref{eq:rec2} uses $d_j$. For example, $S_1=\V_s(b_1,d_0)+\sell_1(f_0,g_0)$. The factor two in the inverse argument cancels the two in \eqref{eq:I}; there is no extra factor multiplying $\V_s(b_1,d_0)$.

Here are the regularity details that justify every use of the inverse. Each forcing vanishes exactly at zero because it is a sum of square integrals. All derivatives of its first derivative near zero are bounded by a polynomial in $1/s$ times $\ee^{-1/(4s)}$. Indeed, differentiating the two triangles of each square produces boundary integrals and diagonal terms, each containing two startup-flat profile factors. Integration up to $s$ preserves the exponent of either such factor, with at most polynomial losses. At the later endpoint $s$,
\[
 x_s^k f^{[k]}(s)=(-1)^k\prod_{i=0}^{k-1}(\alpha^{-1}\partial_s+i)f(s).
\]
For $k\ge1$ the product kills the limit of $f$ at infinity. The $x_s^k$ factor is supplied exactly by $H(t,s)^k$. The early coordinate derivative is integrable there since $k\alpha<1$. Thus derivatives of $\sell_k'$ decay polynomially times $\ee^{-s}$, including terms at the diagonal. For $\V_s'$ in \eqref{eq:rec1}--\eqref{eq:rec2}, at least one factor is a positive-index correction. If evaluated at the late argument it decays there, and if at the early argument its convolution with $\ee^{-(s-t)}$ incurs only a polynomial loss. Derivatives of the two triangular kernels have the same bounds. Induction using Lemma~\ref{lem:inv} now gives the one-factor startup exponent $1/8$ and late decay for every positive-index correction. The base profiles have those properties after subtracting their limits at infinity. Since $L\alpha=1/4<1$, all profiles have $C^L$ extensions in the $x$ coordinate. Only finitely many are needed at any fixed $M$.

Apply the bounded Bernstein arrays separately to the two coordinates of $F=\sum_{i=0}^M r^{-i}f_i$ and $G=\sum_{j=0}^M r^{-j}g_j$. Write $(a_j^*,h_j^*,k_j^*,d_j^*)$ for their four arrays. The actual two occupations are $A=U_F(s)$ and $K=U_G(s)$ on the \emph{same} $(Y,Z)$. Inserting $F,G$ into Lemma~\ref{lem:bilin}, the coefficient of $r^{-j}$ in the variance is $2\V_s(h,b_j)-T_j$, and in the mixed covariance it is $\V_s(h,d_j)+S_j$. They vanish for $1\le j\le M$. Higher terms are uniformly bounded after integration: the terms involving $H^k$ are integrable on the quadrant; every surviving $\V_s$ term has at least one decaying correction, convolved against an integrable exponential kernel. All integrands are bounded near zero. We obtain
\begin{align}
 |\E A-v/2|+|\E K-m|&\est r^{-p}\min(s^2,1),\label{eq:mean}\\
 |\Var A-W|+|\Cov(A,K)-R|&\est r^{-(M+1)}\min(s^2,1).\label{eq:cov}
\end{align}
In particular, with $e_r=r^{-(M+1)}+r^{-p}$,
\begin{equation}\label{eq:raw}
 \left|\E A^2-v^2/4-W\right|\est e_r s^2,\qquad
 \left|\E(AK)-vm/2-R\right|\est e_r s^{3/2}.
\end{equation}
Here $v=O(s)$ and $m$ is bounded. In the second estimate, $s\min(s^2,1)/s^{3/2}$ stays bounded at both ends. Explicitly, writing $w_s=\min(s^2,1)$, the continuous bounds before division are $O(e_r (1+s)w_s)$ for both raw products. Dividing by $s^{3/2}$ for the mixed product or $s^2$ for the square is harmless. A covariance remainder growing as $s^2$ would not suffice for the mixed product at large $s$.

\subsection{The persistent part of the drift}
The arrays at $j=r$ all vanish. At $j=0$ they equal the four limits in \eqref{eq:limits} exactly. The deterministic coordinate $k_j^*$ obeys $|k_j^*|\est j/r$ by the derivative bound and $k_0^*=0$. The survivor identity for $t\le u$ is
\[
 \frac{\E(Y_tY_u)}{r^2}=x_t x_u+r^{-1}x_u(1-x_t).
\]
Its symmetric extension has a quadrant integral bounded independently of $r$, so the second moment of $\int_0^s k_{Y_t}^*\dd t$ is $O(\min(s^2,1))$. For $\int_0^s d_{Y_t}^* Z_t\dd t$, independence of $Z,Y$ and $\E Z_tZ_u=\ee^{-|t-u|}$ give second moment at most $C\int_{[0,s]^2}\ee^{-|t-u|}\dd t\dd u\le C\min(s^2,2s)$. Consequently
\begin{equation}\label{eq:K2}
 |A|\le Cs\quad\text{pathwise},\qquad \E K^2\le C\min(s^2,s).
\end{equation}
The sign contribution does not stop on absorption of the timer. Its second moment, rather than a bound by the timer absorption time, is the relevant estimate.
\section{The positive chain and the endpoint bound}\label{sec:join}
In physical time the hidden state is $(i,j,\sigma)$, consisting of one of the $q$ cyclic phases, a timer level $0\le j\le r$, and a sign $\sigma\in\{-1,1\}$. Start at $(X,i,j,\sigma)=(0,(q-1)/2,r,+1)$. Run the cycle at rate $q$, let $j$ decrease by one at rate $\alpha j/q$, and flip the sign at rate $1/(2q)$. Apart from the visible wrap, the two visible jump rates at this hidden state are
\begin{equation}\label{eq:rates}
 \lambda_{\pm}=D-\frac{a_j^*+h_j^*\sigma}{q}
                 \mp\frac{k_j^*+d_j^*\sigma}{2q^2}.
\end{equation}
For fixed $D,M$ the four arrays are uniformly bounded in $q$. By increasing the threshold for $q$, both rates exceed $D/2$, as do all rates interpolating either reward separately between its stated value and zero. More explicitly, if each array entry has magnitude $\le C_M$, the worst subtraction under either interpolation is $2C_M/q+C_M/q^2<D/2$ for sufficiently large $q$. The total exit rate is bounded for each model. This is an autonomous nonexplosive chain.

At time $n$, the clock contributes $n+J$ independently of the controller and its noise. Given $(Y,Z)$ in controller time through $s=n/q$, the signed noise is a difference of independent Poisson variables with intensities $Dn-A\mp K/(2q)$. Thus the cyclic error is independent of $(A,K)$, but $A$ and $K$ must not be factored. Figure~\ref{fig:controller} separates the two histories. Put $H_n=\law(S_{Dn})$. On lattice measures let $\tau$ denote right shift, $\delta=\tau-I$, $\Delta=\tau+\tau^{-1}-2I$ and $\Dc=(\tau-\tau^{-1})/2$. The conditional noise law can be written $\exp(-A\Delta-(K/q)\Dc)H_n$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{artwork/shared-controller.pdf}
\caption{At a positive integer $n$, the cycle and the controller contribute independent displacements. The integrated intensities $Dn-A\mp K/(2q)$ depend on two occupations of the same timer and sign history. Thus the two Poisson counts are independent conditional on that history, not generally unconditionally.}\label{fig:controller}
\end{figure}

\subsection{Smoothing before taking expectations}
For every Poisson difference kernel with both intensities $\ge Dn/2$ one has $\|\delta^j H\|_1\le\sqrt{j!}(Dn/2)^{-j/2}$. Indeed, for $P\sim\Poi(b)$ the generating function $(1+t)^P\ee^{-bt}$ has product expectation $\ee^{btu}$ at variables $t,u$. The $j$th coefficient times $j!$ has squared mean $j!b^j$, and divided by $b^j$ is the ratio of the $j$th difference of the mass function to that function, up to sign. Cauchy--Schwarz gives the bound and convolution with the other Poisson factor preserves it. The operators $\Dc,\Delta$ are a first and second forward difference times bounded combinations of shifts.

Let $C=K/q$. Taylor-expand the symmetric reward at zero drift through degree two, then the drift at the actual $A$ through its linear term. Expand the coefficient of this linear term through first order in $A$. Each integral remainder acts on kernels with positive intensities as checked after \eqref{eq:rates}. The mean noise law becomes
\[
 H_n-\E A\,\Delta H_n-\E C\,\Dc H_n
 +\tfrac12\E(A^2)\Delta^2 H_n+\E(AC)\Dc\Delta H_n+E_N,
\]
with
\[
 \|E_N\|_1\est_D \E|A|^3/n^3+
       \E(A^2|K|)/(q n^{5/2})+\E K^2/(q^2 n)\est q^{-3}.
\]
For example, the middle term is at most $Cq^{-7/2}\min(\sqrt s,1)$ by \eqref{eq:K2}. Terms of degree two in $C$ remain in the positive drift remainder. No assertion about contraction of a signed approximation is needed.

For each integer $z$, approximate $\tau^z$ by the central stencil
\begin{align*}
 P_z={}&I+z\Dc+\tfrac12z^2\Delta
    +\tfrac16(z^3-z)\Dc\Delta
    +\tfrac1{24}(z^4-z^2)\Delta^2
    +\tfrac1{120}(z^5-5z^3+4z)\Dc\Delta^2 .
\end{align*}
Then $\|(\tau^z-P_z)H\|_1\le C|z|^6\|\delta^6H\|_1$. For $z\ge1$, let $t$ denote the shift indeterminate. The polynomial $t^3P_z(t)$ has degree at most six and the same derivatives through order five at $1$ as $t^{z+3}$, by direct expansion. Its leading coefficient is $(z^5-5z^3+4z)/240$. The Newton remainder after degree five for $t^{z+3}$, divided by $(t-1)^6$, has nonnegative coefficient mass $\binom{z+3}{6}$ (sum the discrete Taylor remainder). The two contributions give the stated norm. The case $z=0$ is exact and reflection gives $z<0$. For a truncation through degree $j<5$ the analogous bound $C_j|z|^{j+1}\|\delta^{j+1}H\|_1$ follows by the same shifted Newton argument: multiply by $t^{\lceil j/2\rceil}$, match derivatives through $j$, and bound each of the finitely many surplus coefficients by $C_j|z|^j$. For $j=1$ this includes the second-difference error in the central rather than forward derivative.

\subsection{The five coefficients}
Convolve the expanded noise law with the distribution of $J$. Use the full stencil on $H_n$. On the $\Delta$, $\Dc$, $\Delta^2$, and $\Dc\Delta$ terms retain clock degrees three, two, one and zero respectively. The omitted norms are bounded, in that order, by constants times
\[
 \frac{|\E A|\E|J|^4}{n^3},\quad
 \frac{|\E K|\E|J|^3}{q n^2},\quad
 \frac{\E A^2\E J^2}{n^3},\quad
 \frac{\E|AK|\E|J|}{q n^2}.
\]
Each is $O(q^{-3})$ by Lemma~\ref{lem:clock}, \eqref{eq:mean} and \eqref{eq:K2}. The full stencil remainder costs $O(\E|J|^6/n^3)=O(q^{-3})$. The additional term $-(\E K/q)\E J\,\Dc^2 H_n$ is $O(q^{-3})$: one may use $|\E J|\est q^{-1}\min(s,1)$, derived at the end of Appendix~\ref{app:clock}, and $|\E K|\est\min(s,1)$.

Subtract $H_n$. For the operators $\Dc$, $\Delta$, $\Dc\Delta$, $\Delta^2$, $\Dc\Delta^2$, the retained coefficients are
\begin{equation}\label{eq:five}\begin{aligned}
 c_1&=\E J-\E K/q,\qquad c_2=\E J^2/2-\E A,\\
 c_3&=\E(J^3-J)/6-\E A\,\E J-(\E K/q)\E J^2/2+\E(AK)/q,\\
 c_4&=\E(J^4-J^2)/24-\E A\,\E J^2/2+\E(A^2)/2,\\
 c_5&=\E(J^5-5J^3+4J)/120-\E A\,\E(J^3-J)/6+\E(A^2)\E J/2.
\end{aligned}\end{equation}
In \eqref{eq:five}, $c_3$ is the coefficient retained after linearizing in $C=K/q$; it is neither an ordinary third moment nor the entire spatial cubic coefficient. Indeed the exact conditional shift-and-noise factor at a formal argument $z$ is
\[
 F(z)=\exp\{zJ-A(2\cosh z-2)-C\sinh z\}.
\]
On the central stencil the cubic coefficient of $\E F$ is $\E[F'''(0)-F'(0)]/6$, because $\sinh z$ has the same first and third derivatives at zero. Expansion gives $c_3+\E(JC^2)/2-\E(C^3)/6$. The last two terms are not canceled separately: the positive-kernel remainder for the full quadratic-and-higher drift terms has already been bounded in norm. The retained mixed term is $+\E(AK)/q$, not $+\E A\,\E K/q$.

The leading part of $q c_3$ is
$\scube/6-vm/2-mv/2+(vm/2+R)=0$. The leading part of $24c_4$ is $u-v-3v^2+12W=0$. These are the two covariance constraints used above. Replacing the drift occupation by an independent copy preserves its mean but leaves a leading residual $-R$ in $q c_3$.

For clarity, put $\ell=1+\log q$ and split time at $s_*=1/(K_*\ell)$ for a sufficiently large absolute $K_*$. The errors from replacing means and raw occupation products by their ideal profiles, divided by $n^{i/2}$ in coefficient $c_i$, are bounded by $Cq^{-1}r^{-p}$ for the first two, $Cq^{-5/2}e_r$ for the third and $Cq^{-2}e_r$ for the fourth. For the third use $|\E J|\est q^{-1}\min(s,1)$, $\E J^2\est s$, \eqref{eq:mean} and \eqref{eq:raw}. For the fourth the two corresponding factors are $\E J^2\est s$ and $s^2$. For $c_5$ no calibration of occupations is needed: $|\E A|\est s$ and $\E A^2\est s^2$.

For $s\ge s_*$, Lemma~\ref{lem:clock} gives clock errors for $c_1/\sqrt n$ and $c_2/n$ at most $Cq^{-7/2}\ell^2$ and $Cq^{-3}\ell^{3/2}$. For $c_4/n^2$, the fourth-moment error is $O(q^{-3}(1+s+s^{-8})/s^2)$. The second-moment error contributes at most $Cq^{-4}(1+s)(1+s^{-1/2})/s^2$. These are $O(q^{-3}\ell^{10})$. In $c_3/n^{3/2}$ the errors involve the third- and first-moment remainders, the latter multiplied by $1+v$, and the second-moment remainder multiplied by $m/q$. They are $O(q^{-7/2}\ell^{b})$ for a fixed finite $b$: at $s\ge1$, $v=O(s)$ and the mean remainder actually decays as $s^{-3/2}$. For $c_5/n^{5/2}$ the signed odd bounds give the same estimate. In particular the largest zero-mode term grows as $s^2/q$, so is bounded after division by $(qs)^{5/2}$ at infinity. Every $q^{-7/2}\ell^{b}$ here is $O_b(q^{-3})$.

For $s<s_*$ the moments used through order five satisfy the last assertion of Lemma~\ref{lem:clock}. The Gaussian profiles in the cancellations are exponentially flat at zero. Each of the remaining finitely many normalized clock terms is therefore bounded by a fixed polynomial in $s^{-1},q$ times $\ee^{-c/s}$, uniformly up to $s_*$. As $s\ge1/q$, increasing $K_*$ makes all of them $O(q^{-3})$. This establishes the bound across the split rather than interchanging a pointwise expansion with the supremum over $n$.

Using the difference norm of each operator, translating by $n$, and dividing by two now gives
\[
 \sup_{n\in\Z,\ n\ge1}\TV(\law(X_n),\law(n+S_{Dn}))
 \est_{D,M} q^{-3}\ell^{10}+q^{-1}r^{-p}+q^{-2}r^{-(M+1)}.
\]
The chosen $r$ gives $r^{-p}\le q^{-3}$ and $r^{-(M+1)}\le q^{-1}$. All $q(r+1)$ timer-phase combinations and both signs are charged. Since
\[
 2 q^{1+1/(M+1)}\le Q\le6 q^{1+1/(M+1)},
\]
the upper charge inequality yields $q^{-3}\le6^{\gamma_M}Q^{-\gamma_M}$. Writing $a=1+1/(M+1)$, successive admissible charges satisfy $Q(q+2)/Q(q)\le 3(1+2/q)^a$. Under an arbitrary sufficiently large budget use the largest affordable such chain. Choosing $M$ with $\gamma_M>\beta$ absorbs the logarithm and proves Theorem~\ref{thm:main}. Neither this comparison nor the controller estimates control $M$ increasing with $q$. The result is uniform in the observation index, not in joint path events, and supplies no matching lower bound.
\appendix
\section{Proof of the discrete clock estimates}\label{app:clock}
Let $u_q=(q-1)/2$, $Y=(N-qn)/q$ and $g(a)=-a/q$ on centered residues $-u_q\le a\le u_q$. Then $J=Y+g(N\bmod q)$. If $c_{j,q}(l)$ is the discrete Fourier coefficient of $g^j$ with the negative sign in the transform, then for $k\le5$
\begin{equation}\label{eq:alias}
 \E J^k=\sum_{j=0}^k\binom{k}{j}\sum_{|l|\le u_q} c_{j,q}(l)
 \left.\partial_z^{k-j}\exp\{q^2s(\ee^{w/q}-1-w/q)\}\right|_{z=0},
 \qquad w=z+2\pi i l.
\end{equation}
This follows by the binomial theorem and the exponential generating function of the centered Poisson variable. The centering contributes $\ee^{-2\pi iln}=1$. For the Gaussian counterpart use the continuous Fourier coefficient $c_j(l)$ of $(-x)^j$ on $[-1/2,1/2]$ and the Gaussian factor $\exp(sw^2/2)$. Gaussian damping justifies the resulting derivatives and integrals, for example by first damping the Fourier series by $\rho^{|l|}$ and then taking $\rho\uparrow1$. The finite grid is at the midpoints, so composite midpoint quadrature gives $|c_{j,q}(l)-c_j(l)|\le C_j(1+|l|)^2/q^2$ by differentiating $(-x)^j\ee^{-2\pi ilx}$ within each cell. No periodic smoothness across the endpoints is required.

For the first two moments it is useful to pair conjugate modes explicitly. Put $a=\pi l/q$, $L_q=2q^2\sin^2a$, $\psi=q^2s(\sin(2a)-2a)$, and $\beta_l=2\pi^2l^2$. Differentiating the finite Dirichlet sum at $2a$ gives $c_{1,q}(l)=-i(-1)^l/(2q\sin a)$ and $c_{2,q}(l)=(-1)^l\cos a/(2q^2\sin^2a)$ for $l\ne0$. The paired nonzero summands in the mean and in the second moment are respectively
\[
 \frac{(-1)^l\ee^{-L_qs}\sin\psi}{q\sin a},
 \qquad (-1)^l\ee^{-L_qs}\left(4s\cos(a+\psi)
 +\frac{\cos a\cos\psi}{q^2\sin^2a}\right).
\]
Their zero modes are $0$ and $s+(1-q^{-2})/12$. The Gaussian second moment has zero mode $s+1/12$ and paired summands $(-1)^l(4s+2/\beta_l)\ee^{-\beta_l s}$. Poisson summation for $\sum_{l\ge1}\ph_s(a_l)$ gives the alternate expression $m=(4\pi^2/3)s\sum_{l\ge1}(-1)^{l+1}l^2\ee^{-\beta_l s}$. For $l\le q/4$ use
\[
 L_q=\beta_l+O(l^4/q^2),\quad \psi=-4\pi^3s l^3/(3q)+O(sl^5/q^3),
 \quad (q\sin a)^{-1}=(\pi l)^{-1}+O(l/q^2).
\]
Then the mean summand differs from its corresponding summand in $m/q$ by at most $Cq^{-3}(sl^4+s^2l^6+s^3l^8)\ee^{-csl^2}$ using the cubic sine remainder. The second-moment error is at most $Cq^{-2}(1+sl^2+s^2l^4+s^3l^6)\ee^{-csl^2}$, by $|1-\cos v|\le v^2/2$. The bound $\sum_{l\ge1}l^b\ee^{-csl^2}\le C_b s^{-(b+1)/2}$ gives the first two estimates. The omitted tail of either sum and the finite high modes are exponentially small in $q^2s$, up to fixed polynomial factors, since $q^2s\ge q$.

For the odd third and fifth moments expand the factor in \eqref{eq:alias} on the low modes in $\epsilon=1/q$:
\[
 \ee^{sw^2/2}\left(1+\epsilon sw^3/6\right).
\]
At $z=0$, for up to five $z$ derivatives the error including quadrature is at most $Cq^{-2}(1+s)^7(1+|l|)^{24}\ee^{-csl^2}$ on nonzero modes. Indeed the exponent for intermediate $0\le\epsilon\le1/q$ has real part at most $-csl^2$. Its first two $\epsilon$ derivatives cost at most $Cs(1+|l|)^3$ and $Cs(1+|l|)^4$, as follows by writing the exponential remainder in integral form. Taking five $z$ derivatives adds at most five more factors, within the displayed polynomial. The high finite modes have $\ee^{-cq^2s}$ damping and derivative factors polynomial in $q,s$; the omitted Gaussian modes have the same tail bound times a polynomial. Summation of the low modes costs $O(q^{-2}(1+s^{-13}))$. For $s\ge1$ all nonzero modes retain exponential decay; one must keep the zero modes separate.

The Gaussian odd moments vanish by symmetry. Integrating the first-order term on rounding cells gives, for odd $k$,
\[
 -\tfrac{s}{6}\int_\R \round{x}^{k}\ph_s'''(x)\,\dd x
 =\tfrac{s}{3}\sum_{l\ge1}[l^k-(l-1)^k]\ph_s''(a_l).
\]
For $k=3$ this is $m+\scube$; the cubic zero mode is exactly $s/q$. For $k=5$ the exact zero mode is $10s^2/q+s/q^3+10c_{2,q}(0)s/q$, where $c_{2,q}(0)=(1-q^{-2})/12$. The first-order nonzero modes are bounded by $C(1+s^{-13})$ after summation before the $1/q$ factor. This proves the signed estimates without replacing the fifth moment by an absolute moment.

For the rough fourth-moment bound it is enough to expand to order zero. The tilted cumulants for the Poisson derivative polynomial are $qs(\ee^{2ia}-1)$ and $sq^{2-j}\ee^{2ia}$ for $j\ge2$; the Gaussian ones are $2\pi ils$, $s$ and zero thereafter. On $l\le q/4$ the respective first- and second-cumulant errors are $O(sl^2/q)$ and $O(sl/q)$, and higher cumulants of orders three and four are $O(s/q)$. Along with the preceding phase and quadrature bounds these give a summand error $Cq^{-1}(1+s)^5(1+l)^{12}\ee^{-csl^2}$. Its sum is $O(q^{-1}(1+s^{-8}))$. Odd residue powers have zero mean on the centered grid. The fourth-moment zero-mode difference is $O((1+s)/q^2)$ from $\E Y^4=3s^2+s/q^2$ and the even residue moments; the coefficient of $s^2$ agrees exactly. This proves the fourth estimate.

Finally $|J|\le2|Y|$. The centered sixth Poisson moment at mean $\lambda$ is $\lambda+25\lambda^2+15\lambda^3$, yielding the absolute bounds since $\lambda=qn\ge1$. A Poisson Chernoff bound at deviation $q/2$ gives $\Pr(J\ne0)\le2\exp[-(q/2)^2/(2(\lambda+q/6))]\le2\ee^{-1/(10s)}$. H\"older supplies the improved bounds below degree six. For the auxiliary $|\E J|\est q^{-1}\min(s,1)$, the mean expansion immediately suffices for $s\ge1$. For $s<1$ split at $1/(K_*\ell)$ as in Section~\ref{sec:join}. Above it $q^{-3}s^{-3/2}\est q^{-1}s$ and $m=O(s)$. Below it $|\E J|\est\sqrt s\,\ee^{-c/s}\est q^{-1}s$ for $K_*$ large. This finishes Lemma~\ref{lem:clock}.

\section{Positivity and size of the target variance}\label{app:W}
Write $D_4=u-v$ and let $\overline\Phi,\ph$ denote the standard Gaussian upper tail and density. Summation over rounding cells gives
\begin{align*}
 v&=2\sum_{l\ge1}(2l-1)\overline\Phi(a_l/\sqrt s),&
 v'&=2s^{-3/2}\sum_{l\ge1}a_l^2\ph(a_l/\sqrt s),\\
 D_4'&=s^{-3/2}\sum_{l\ge2}a_l^2(4a_l^2-1)\ph(a_l/\sqrt s),&
 12W'&=6vv'-D_4'.
\end{align*}
If $t=1/(8s)\ge1$ and $x=1/(2\sqrt s)$, the $l=1$ terms and Mills' inequality $\overline\Phi(x)\ge\ph(x)x/(1+x^2)$ bound the ratio $D_4'/(6vv')$ by
\[
 \sum_{l\ge2}\tfrac14 b_l^2(b_l^2-1)\ee^{-(b_l^2-2)},\qquad b_l=2l-1 .
\]
Indeed before dropping $t$ the summands contain $\sqrt{2\pi}(1+x^2)/(6x)<\sqrt t$ and $\ee^{-(b_l^2-2)t}$, whose product with $\sqrt t$ decreases on $t\ge1$. The first term is $18\ee^{-7}$ and successive ratios are at most $(25/3)\ee^{-16}<1/10$. Hence $D_4'<3vv'$, so $vv'/4\le W'\le vv'/2$. Integration bounds $W$ between $v^2/8$ and $v^2/4$. The first Gaussian tail gives $v\asymp\sqrt{s}\ee^{-1/(8s)}$, by upper and lower Mills bounds; this also proves the small-time size in Lemma~\ref{lem:ends}. Differentiating the rapidly converging sums shows that every fixed derivative has the same exponential times a power of $1/s$, with exponent $9/8$ for $D_4$. The formulas for $m,\scube$ give exponents $1/8,9/8$ respectively, including derivatives.

For $s\ge1/8$, set $d=v-(s+1/12)$, $b=\beta_l$. Integrating the powers of the rounding error on each midpoint cell (or using the continuous version of \eqref{eq:alias}) yields
\begin{align*}
 d&=\sum_{l\ge1}(-1)^l(4s+2/b)\ee^{-bs},\\
 u&=3s^2+s/2+1/80+
  \sum_{l\ge1}(-1)^l[-16bs^3+(2-12/b)s+1/b-12/b^2]\ee^{-bs}.
\end{align*}
For example expand $(x+g(x))^4$ with the periodic extension of $g(x)=-x$ on the central cell, and use $\E[G_s^k\ee^{itG_s}]=i^{-k}\partial_t^k\ee^{-st^2/2}$ for each Fourier coefficient of $g^j$, obtained by $j$ integrations by parts. The displayed series give the stated late expansion for $W$. In particular
\[
 12W'=1+6dd'+\sum_{l\ge1}(-1)^l E_l\ee^{-bs},\quad
 E_l=-16b^2s^3+24bs^2+(24-4b)s+2+12/b.
\]
Writing $y=bs\ge9/4$, one has $E_l=(-16y^3+24y^2+24y+12)/b+2-4y<0$: the cubic in parentheses decreases to the right of $9/4$ and has value $21/4$ there. Thus the first summand is positive. To bound the rest, use $18l^2<b<20l^2$ and $S=\sum_{l\ge1}l^2\ee^{-9l^2/4}<10/81$ (successive ratios $<1/10$). The factors $(4s+2/b)\ee^{-bs}$ and $(4bs-2)\ee^{-bs}$ decrease for $s\ge1/8$, giving $|d|\le(11/18)S$, $|d'|\le10S$. For $l\ge2$ all the monomials through degree three in $s$ times $\ee^{-bs}$ decrease on this range, so
\[
 |E_l|\ee^{-bs}\le(107/3)l^4\ee^{-9l^2/4}.
\]
The sum from $l=2$ is less than $(17120/27)\ee^{-9}$ by its first term and a ratio $<1/10$. Together these bounds give $6|dd'|+\sum_{l\ge2}|E_l|\ee^{-bs}< (110/3)(10/81)^2+17120/(27\cdot8000)<2/3$, since $\ee^9>8000$. This proves positivity on the remaining half-line. Finally $\sum_{l\ge1}\ph_s(a_l)=1/2+\sum_{l\ge1}(-1)^l\ee^{-\beta_l s}$ by Poisson summation. Differentiating for the weighted second and fourth powers of $a_l$ in \eqref{eq:R} gives $\scube=s+O((1+s)^3\ee^{-2\pi^2s})$, while $m$ decays with the same exponential. This proves all the large-time estimates including their fixed derivatives.

\section*{Notes on the construction}
The prepared ring in \cite[Theorem~3]{ring} is the starting point. The shared sign belongs to our construction on that ring; we do not claim that every autonomous chain attaining the stated rate must use it. Positive moment matching has other uses: Lo and Mijatovi\'c \cite[\S2.3]{lo} select jump intensities to match infinitesimal moments, and Reisinger \cite{reisinger} studies which lattice directions permit nonnegative transition probabilities with given local moments. Our error criterion instead compares visible laws at all positive integer times.

Several ingredients have classical forms. Janson's continuous rounding formula \cite[Theorem~2.3]{jansoncont} complements the discrete formula in \cite{janson}; the former yields the Gaussian zero mode and its oscillatory corrections. For the smoothing estimate, Charlier orthogonality gives the Poisson difference norm bound used in Section~\ref{sec:join} \cite[Lemma~2.1]{charlier}. The transform and moments of specified Markov rewards are treated in \cite[Theorem~6.1 and \S7]{rewards}; here the reward profiles are chosen to fit a prescribed variance and cross-covariance from a fixed start.

The paired survival counts in \eqref{eq:chaos} have the fourfold sampling structure of Aitken and Gonin \cite{aitken}; for related polynomial expansions of sums of correlated Bernoulli pairs, see Diaconis and Griffiths \cite{diaconis}. The degree-weighted one-time variance identity used to bound the tail is the Bernoulli specialization of \cite[Lemma~3.1]{jackknife}. The mean correction in \eqref{eq:Bern} is Micchelli's iterated Bernstein combination \cite{micchelli,agrawal,guan}. Section~\ref{sec:timer} uses these ingredients to control the integrated covariance of the timer, not just its binomial marginal.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}